\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[margin=31mm,top=28mm,bottom=30mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,76,103}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Three Fibonacci generating families for Euler sums},
 pdfauthor={Liang Hao},
 pdfsubject={Spanning Euler sums over the rationals with odd denominator},
 pdfkeywords={Euler sums, multiple polylogarithms, confluence, Zlobin conjectures}]{hyperref}
\usepackage{bookmark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{E^{(2)}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\s}{\mathbf s}
\newcommand{\eps}{\boldsymbol\epsilon}
\newcommand{\half}{\tfrac12}
\newcommand{\sh}{\mathbin{\mathrm{sh}}}
\newcommand{\emp}{\varnothing}
\newcommand{\al}[1]{\langle #1\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\reg}{\operatorname{reg}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Le}{\operatorname{Le}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/pdf/#1}{arXiv:#1}}
\newcommand{\oaipaper}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1-December-11-2026/paper.pdf}{\emph{#2}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\title[Fibonacci generators for Euler sums]{Three Fibonacci generating families for Euler sums}
\author{Liang Hao}
\date{16 December 2026}

\begin{document}
\begin{abstract}
We prove that, for every positive weight \(w\), each of the three
families
\[
 \bigl(\Li_{\s}(\half)\bigr)_{\s\in B_w},\qquad
 \bigl(\Li_{\s}(-1)\bigr)_{\s\in B_w},\qquad
 \bigl(\Le_{\s}(-1)\bigr)_{\s\in B_w}
\]
spans the convergent Euler sums of weight \(w\) with rational
coefficients of odd denominator. Here \(B_w\) consists of the
compositions of \(w\) into ones and twos, and \(\Li\) and \(\Le\)
denote the strict and weak multiple polylogarithms. This proves
Zlobin's Conjecture~6 and the spanning parts of Conjectures~4 and~9.
We give two proofs of the numerical assertions in Conjectures~3, 4,
5 and~9, one using Goel's dimension formula and one using OpenAI's
period orbit bound and the \'{e}tale realization comparison.
Together with the earlier proofs of Conjectures~1, 7 and~8 and our
disproof of Conjecture~2 in the companion paper, these results
resolve all nine numbered conjectures in Zlobin's paper.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The problem is to express every convergent Euler sum of weight \(w\)
as a linear combination with rational coefficients of odd denominator,
using any one of the three families proposed by Zlobin
\cite[Conjectures~4--6 and~9]{Zlobin}. These consist of strict multiple
polylogarithms at \(1/2\), strict values at \(-1\), and weak values
at \(-1\), each indexed by compositions of \(w\) into ones and twos.
The coefficient ring is \(R=\Z_{(2)}=\{a/b\in\Q:a,b\in\Z,\ b\text{ odd}\}\).
Rescaling the values by powers of \(2\) can change their \(R\)-span
because \(1/2\) lies outside \(R\).

We complete the resolution of all nine numbered conjectures in
Zlobin's \emph{Special values of generalized polylogarithms}
\cite{Zlobin} by combining the results proved here with our disproof
of Conjecture~2 \cite{LiangCounterexample} and the earlier proofs of
Conjectures~1, 7 and~8. The proof via motivic bases uses the period
orbit bound \textup{(M)} and the \'{e}tale realization comparison
\textup{(Z)} stated in Section~\ref{sec:comparison}.

Euler sums extend multiple zeta values by allowing a sign on each
summation variable. For a composition \(\s=(s_1,\ldots,s_d)\)
of an integer \(w\ge1\)
and signs
\(\eps=(\epsilon_1,\ldots,\epsilon_d)\in\{\pm1\}^d\), put
\begin{equation}\label{eq:euler}
 Z(\s,\eps)=
 \sum_{n_1>\cdots>n_d\ge1}
 \frac{\epsilon_1^{n_1}\cdots\epsilon_d^{n_d}}
      {n_1^{s_1}\cdots n_d^{s_d}},
 \qquad (s_1,\epsilon_1)\ne(1,1).
\end{equation}
The weight is \(w\) and the depth is \(d\). We take the limit with
\(n_1\le N\) as \(N\to\infty\). Let \(\E_w\subset\mathbb R\) be the
\(R\)-module generated by the unscaled numbers \eqref{eq:euler},
and let \(E_w\) be their rational span. In the same index order,
the strict and weak multiple polylogarithms for \(|z|<1\) are
\[
 \Li_{\s}(z)=\sum_{n_1>\cdots>n_d\ge1}
 \frac{z^{n_1}}{n_1^{s_1}\cdots n_d^{s_d}},
 \qquad
 \Le_{\s}(z)=\sum_{n_1\ge\cdots\ge n_d\ge1}
 \frac{z^{n_1}}{n_1^{s_1}\cdots n_d^{s_d}} .
\]
We use the same series at \(z=-1\), with convergence justified in
Section~\ref{sec:values}. In particular,
\(\Li_{\s}(-1)=Z(\s,(-1,1,\ldots,1))\) has one negative sign, on the
largest summation variable. Let \(B_w\) consist of the ordered
compositions of \(w\) into ones and twos, with the empty composition
at \(w=0\). Its size \(f_w\) satisfies \(f_0=f_1=1\) and
\(f_w=f_{w-1}+f_{w-2}\) for \(w\ge2\), by sorting according to the
first part.

\begin{theorem}[Odd-denominator spanning]\label{thm:main}
For every \(w\ge1\), each of the following three families generates
\(\E_w\) over \(R\).
\begin{equation}\label{eq:three}
 \bigl(\Li_{\s}(\half)\bigr)_{\s\in B_w},\qquad
 \bigl(\Li_{\s}(-1)\bigr)_{\s\in B_w},\qquad
 \bigl(\Le_{\s}(-1)\bigr)_{\s\in B_w}.
\end{equation}
\end{theorem}

Let \(L_w\) be the rational span of all \(\Li_{\s}(\half)\) of
weight \(w\). The numbering below follows \cite[\S8, pp.~24--27]{Zlobin}.

\begin{samepage}
\begin{corollary}[Spanning in Zlobin's conjectures]\label{cor:zlobin}
Every \(\Li_{\s}(\half)\) of weight \(w\) is an \(R\)-linear combination
of \(\Li_{\mathbf t}(\half)\) with \(\mathbf t\in B_w\).
The rational spans satisfy \(L_w=E_w\), and each family in
\eqref{eq:three} spans this common space over \(\Q\).
This proves Conjecture~6 and the spanning parts of
Conjectures~4 and~9. The strict \(-1\) case also implies the
unrestricted-index spanning in Conjecture~1.
\end{corollary}
\end{samepage}

\begin{proof}
The substitution \(u=t/(1+t)\) expresses every \(\Li_{\s}(\half)\)
as an integer linear combination of weight-\(w\) strict values at
\(-1\), as shown in Section~\ref{sec:values}. Thus \(L_w\subseteq E_w\),
and Theorem~\ref{thm:main} gives the required expansion over \(R\).
Since the strict half-argument family belongs to \(L_w\) and spans
\(E_w\), we have \(L_w=E_w\). Both negative-argument families span
the same space by the theorem. Allowing all indices in the strict
\(-1\) family gives the corresponding spanning assertion of
Conjecture~1. Zlobin's equivalences give the remaining formulations
of Conjecture~1 \cite[p.~12]{Zlobin}.
\end{proof}

Each spanning family has \(f_w\) elements, so the numerical basis
assertions reduce to \(\dim_{\Q}E_w=f_w\).
The proof uses the finite-path comparison of Section~\ref{sec:comparison}
on the affine line punctured at \(0,1,-1\).
The two inputs are OpenAI's period orbit bound \textup{(M)}
\cite[Theorem~7.3]{Orbit} and \'{e}tale realization comparison
\textup{(Z)} \cite[Lemma~3.1]{Odd}.

\begin{corollary}[Numerical bases]\label{cor:goel}
Assume \textup{(M)} and \textup{(Z)} of Section~\ref{sec:comparison}.
For every \(w\ge1\), each family in \eqref{eq:three} is an
\(R\)-basis of \(\E_w\) and a \(\Q\)-basis of \(L_w=E_w\).
In particular, Zlobin's
Conjectures~3, 4, 5 and~9 follow.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:real} identifies \(E_w\) with the weight-\(w\)
motivic space, of dimension \(f_w\) by Corollary~\ref{cor:motivic}.
By Corollary~\ref{cor:zlobin}, this is also the dimension of \(L_w\),
which gives Conjecture~3.
Each spanning family has \(f_w\) entries, so it is independent over
\(\Q\) and hence over \(R\). The \(\Q\)-bases of \(L_w\) and \(E_w\)
give Conjectures~4 and~9, respectively. The independence of the
strict \(1/2\) family gives Conjecture~5.
\end{proof}

The same numerical conclusions follow directly from Goel's dimension
formula. Goel's level-two sums use signs in \(\{1,-1\}\). Reversing
the order of the paired exponents and signs in his equation (1.2)
identifies their rational span in weight \(w\) with \(E_w\).
The level-two Deligne--Glanois basis in his Table~2 consists
of strict \(-1\) values with odd indices
multiplied by powers of \((2\pi i)^2\). Its cardinality in weight \(w\)
gives \(\dim_{\Q}E_w=f_w\)
\cite[Theorem~1.3(2), Table~2 and Remark~5.1(2)]{Goel}.
Goel derives this dimension from his period theorem for mixed Tate
motives over number fields. That theorem uses motivic universality
(M1) along with the period orbit bound (P1) and \(p\)-adic realization
compatibility (R1) \cite[Theorem~1.1 and \S1.1]{GoelMT}
\cite[Table~3]{Goel}.

The signed Euler-sum algebra described in the 15 December working
manuscript gives the same dimension by counting weighted monomials
in its generators. Its description uses the geometric period comparison
and change-of-embedding results stated in that manuscript
\cite[\S3.1 and Theorem~10.7]{LiangSigned}.

\paragraph{Zlobin's conjectures.}
Corollary~\ref{cor:zlobin} proves Conjecture~6 and the spanning parts
of Conjectures~4 and~9 unconditionally. It also identifies \(L_w\)
with \(E_w\). Under \textup{(M)} and \textup{(Z)},
Corollary~\ref{cor:goel} proves the dimension formula for \(L_w\)
in Conjecture~3, the three bases of \(L_w\) in Conjecture~4, and
the independence of the strict \(1/2\) family in Conjecture~5.
Since \(L_w=E_w\), the strict \(-1\) basis of \(L_w\) is also a
basis of \(E_w\), proving Conjecture~9.

Conjecture~1 follows from Deligne's spanning theorem and Zlobin's
equivalences, as explained in Section~\ref{sec:related}. For ordinary
multiple zeta values, OpenAI's numerical Hoffman basis theorem proves
that the values with indices in \(\{2,3\}\) form a rational basis,
as asserted in Conjecture~8. Counting those basis elements in each
weight gives the dimension in Conjecture~7
\cite[Theorem~1.2 and equation~(1.1)]{Odd}.

Conjecture~2 asserts that double shuffle generates all algebraic
relations among alternating multiple zeta values
\cite[Conjecture~2, p.~24]{Zlobin}. Summing over the four sign choices
multiplies the unsigned summand by \(4\) when both \(n_1\) and \(n_2\)
are even and by \(0\) otherwise. Writing \(n_i=2m_i\) in the surviving
terms contributes a factor of \(2^{-8}\), so
\[
 Z((6,2),(1,1))=
 64\!\!\sum_{\epsilon_1,\epsilon_2\in\{\pm1\}}
 Z((6,2),(\epsilon_1,\epsilon_2)).
\]
In \emph{Counterexamples to completeness conjectures for
alternating multiple zeta values}, we give a linear functional
that vanishes on the full level-two double shuffle ideal in the
formulation cited by Zlobin. The functional takes the value
\(-1020\) on the formal difference of these two sides, proving
that Conjecture~2 is false \cite[Theorem~1]{LiangCounterexample}.
A weight-eleven duality identity gives a second counterexample to
Conjecture~2. Its class is also nonzero modulo Zhao's published
standard relations at level two, which include regularized
distribution \cite[Theorem~2]{LiangCounterexample}.

\subsection{Zlobin's families and finite-weight results}
The count \(f_w\) appears in Broadhurst's conjectural enumeration
of Euler sums \cite[(14)]{Broadhurst}. Zlobin specified the three
families \eqref{eq:three} in his Conjecture~4 and gave integral
changes of generators between the two strict families in
Proposition~1. For Conjecture~6 Zlobin reports
verification from tables through weight five and numerical tests
through weight nine
\cite[\S8, pp.~25--26]{Zlobin}.

Zhao's Conjecture~2.9 states the rational spanning problem for the
strict \(-1\) family \cite{Zhao}. He gave integer expansions in that
family in weights two through four and rational expansions in weight
five \cite[Propositions~3.1, 3.3, 3.5 and~3.6]{Zhao}. Weight one is
immediate. Conrad and Zhao \cite[\S3]{ConradZhao} studied integral
bases in these weights under the Fibonacci dimension conjecture.
Bl\"umlein, Broadhurst and Vermaseren state the strict \(-1\) pattern
in iterated-integral notation
\cite[Appendix~A, Conjecture~4, (A.29)--(A.30)]{BBV}. Zhao restated
the numerical basis assertion as Conjecture~4 in \cite{Zhao24}.

We also recover finite cases of Theorem~\ref{thm:main} from existing
tables. In weights through five, expressing each family in Zhao's
integer generators gives matrices of odd determinant. The requisite
tables already appear in the 29 May 2007 version
\cite[Propositions~3.1, 3.3, 3.5 and~3.7]{Zhao2}. From the
complete rational Euler sum tables of the \emph{Multiple Zeta Value
Data Mine} \cite[\S7]{BBV} \cite{BBVtables}, we obtain the same spanning
conclusions through weight eleven. For each weight, we express all
tabulated sums in the strict \(-1\) family and check that every
coefficient has odd denominator. The two matrices for the other
families in these coordinates are invertible modulo two, hence over
\(R\) by the adjugate formula. The finite-weight conclusion
combines the original table identities with these changes of
generators. Theorem~\ref{thm:main} proves the same odd-denominator
spanning assertions in every weight by confluence.

\subsection{Comparison with earlier spanning and basis results}
\label{sec:related}
Hirose and Sato's confluence formula
\cite[Definitions~2.21--2.25 and Theorem~2.26]{HS} is the input for
our proof. Their Theorems~3.1 and~3.10 give explicit reductions
over \(R\) for Euler sums scaled by \((-2)^d\).
In decreasing order their generators have only the outer sign
negative and all parts except possibly the innermost odd.
Removing the depth factors gives rational spanning. Differences in
depth can introduce powers of two in denominators. We apply the
confluence formula directly to integrals for the unscaled sums.

Deligne \cite[\S7.1 and Theorem~7.2, p.~131]{Deligne} obtained rational
spanning by powers of \((2\pi i)^2\) and products of strict \(-1\)
values indexed by Lyndon words in positive odd integers. Deligne
uses the alphabet order \(\cdots\prec 5\prec 3\prec 1\). A Lyndon
word is a nonempty word strictly smaller in lexicographic order than
each of its nonempty proper suffixes. Since
\((2\pi i)^2=48\Li_2(-1)\), the shuffle product interleaves the
integral words and expresses the products as strict \(-1\) values
with unrestricted indices. Together with Zlobin's
equivalences, this gives the earlier proof of his Conjecture~1
\cite[p.~12]{Zlobin}.

Glanois studies motivic bases and Galois descents at several
cyclotomic levels. Her level-two motivic basis consists of products
of powers of \(\zeta(2)\) and strict \(-1\) values with odd indices.
She proposes the strict \(-1\) family with indices in \(\{1,2\}\)
as a motivic basis \cite[\S4.4.1 and Corollary~4.5]{Glanois}.
Corollary~\ref{cor:motivic} proves the proposed basis assertion
and gives motivic bases for the other two families in
\eqref{eq:three}.

In weight two, the periods of Glanois's displayed family are
\(\zeta(2)\) and \(\Li_{1,1}(-1)\)
\cite[pp.~26--27 of the arXiv version]{Glanois}. Zhao's weight-two
reduction gives
\(\E_2=R\Li_2(-1)+R\Li_{1,1}(-1)\)
\cite[Proposition~3.1]{Zhao2}. The depth-one formula gives
\(\Li_2(-1)=-\zeta(2)/2\), and shuffle gives
\(\Li_{1,1}(-1)=\log^2(2)/2\). These generators are rationally
independent by the Gelfond--Schneider argument for \(\pi^2\)
and \(\log^2(2)\) in \cite[p.~24]{Zlobin}. Glanois's displayed
family multiplies the first generator by \(-2\), so the quotient
of \(\E_2\) by its span is \(R/2R\), of order two.

Charlton \cite[Theorem~1.3]{Charlton} proved a motivic basis theorem
for regularized multiple \(t\)-values, whose summation variables are
odd. Machida \cite[Theorem~1.1]{Machida} proved rational spanning by
convergent multiple \(s\)-values. Both families use the index set
\(B_w\). Machida fixes a negative sign at every part \(1\) and sums
over both signs at each part \(2\), so the numerator for
\(s(1,1)\) is \((-1)^{n_1+n_2}\).

For ordinary multiple zeta values, Brown proved that the Hoffman
family with indices in \(\{2,3\}\) is a motivic basis and spans
the numerical values \cite[Theorems~1.1 and~7.4]{Brown}. Hirose
proved that the numerical spanning coefficients can be chosen to
have odd denominators \cite[Theorem~4 and Corollary~5]{Hirose}.

\subsection{Proof strategy}
We represent Euler sums by iterated integrals, using words whose
letters record the poles. Confluence expresses integrals with moving
poles in terms of integrals with fixed poles. Modulo \(2\E_w\), the
first application removes the pole \(1\). A second application uses
the moving pole \(-z^2\), which tends to \(-1\) as \(z\) tends to \(1\).
Its difference from \(0\) vanishes to order two. The difference
between the negative poles has simple zeros at \(z=\pm1\), so only
that pair contributes modulo two to deletions at adjacent letters.

Collect the reduced integral values as coefficients of a polynomial
in the noncommuting letters \(X,V\) for the poles \(0,-1\). The second
reduction expresses this polynomial as a linear combination of
products of \(V\) and \(XV+VX\). Their least words in the order \(X<V\)
are \(V\) and \(XV\). Concatenating these least words, one per part,
gives the integral words for the prescribed strict \(-1\) family.
A change of variable gives the matrix for the strict \(1/2\) values.
Grouping equal summation variables gives the matrix for the weak
\(-1\) values, including terms where the merged part exceeds two.
Both matrices have the same diagonal blocks as the matrix for the
strict \(-1\) family. All three are invertible modulo \(2\).
Since \(\E_w\) is finitely generated over \(R\), Nakayama's lemma
gives spanning over \(R\) for each family.

\section{Words and integral regularization}\label{sec:words}

Use letters \(X=e_0,\ U=e_1,\ V=e_{-1}\) for the forms
\(\omega_a=\dd t/(t-a)\). For \(0<x\le1\) we write words outermost
first, reversing the convention in \cite[Definition~2.8]{HS}. For
convergent integrals this gives
\[
 I_x(e_{a_1}\cdots e_{a_k})
 =\int_{x>t_1>\cdots>t_k>0}\prod_{j=1}^k\frac{\dd t_j}{t_j-a_j},
 \qquad I_x(\emp)=1 .
\]
Here \(\emp\) denotes the empty word. Put \(I=I_1\). A nonempty word
is admissible on the unit interval if its first letter differs from
\(U\) and its last from \(X\). These words are absolutely integrable.
To see this, split the simplex at \(1/2\), which separates a possible
singularity at \(0\) from a possible singularity at \(1\). For the
variables below \(1/2\), the innermost form is bounded. With the
innermost variable fixed at \(v\), the absolute integral of each
remaining form from \(v\) to \(1/2\) is \(O(1+|\log v|)\).
The lower-cutoff error at \(h\) is therefore
\(O(h(1+|\log h|)^k)\) for a word of length \(k\). The same
lower-end estimate applies when \(x\) ranges over a compact
subinterval of \((0,1)\) and the last letter differs from \(X\).
Above \(1/2\), the outermost form of an admissible word is bounded.
Fixing that variable at \(v\) gives \(O(1+|\log(1-v)|)\) per
remaining upper-half variable, so the upper-cutoff error at \(x\)
is \(O((1-x)(1+|\log(1-x)|)^k)\).

For the signs in \eqref{eq:euler}, put
\(\eta_j=\epsilon_1\cdots\epsilon_j\). The integral formula is
\begin{equation}\label{eq:dictionary}
 Z(\s,\eps)=(-1)^d I\bigl(X^{s_1-1}e_{\eta_1}
                      \cdots X^{s_d-1}e_{\eta_d}\bigr).
\end{equation}
Indeed, for \(x<1\), expand each form at a nonzero pole as
\(\dd t/(t-\eta)=-\sum_{m\ge1}\eta^m t^{m-1}\dd t\).
The sum of the absolute terms of each geometric series is bounded
on \([0,x]\), so the lower-end estimate justifies termwise integration.
In the termwise integrations, the positive integers \(m\) from
right to left add to the successive integers \(n_d,\ldots,n_1\).
The gaps \(n_j-n_{j+1}>0\), with \(n_{d+1}=0\), contribute
\(\prod_j\eta_j^{n_j-n_{j+1}}=\prod_j\epsilon_j^{n_j}\).
Each integration at a zero pole supplies one further inverse power,
giving the sum in \eqref{eq:euler} with an extra \(x^{n_1}\).
For \(n_1=n\), the inner sum is \(O((1+\log n)^{d-1})\) by the
harmonic sum bound, with inner factor \(1\) at depth one.
Its successive difference is \(O((1+\log n)^{d-1}/n)\), since the
new terms for \(d>1\) have \(n_2=n\). This gives absolute convergence
for \(s_1>1\). If \(s_1=1\), then \(\epsilon_1=-1\), and the inner
sum divided by \(n\) tends to zero with successive differences
\(O((1+\log n)^{d-1}/n^2)\). Summation by parts against \((-1)^n\)
gives convergence in this case. Abel's theorem gives the series
limit as \(x\) tends to \(1\). The upper-cutoff estimate identifies
the integral limit with \(I\) in \eqref{eq:dictionary}.
Every admissible word gives such a sum by reading the runs of \(X\)
and recovering \(\epsilon_j=\eta_{j-1}\eta_j\) with \(\eta_0=1\).

\subsection{The two endpoints}
We extend \(I_x\) to all words by regularization. First integrate
over \(h<t<x\) for \(0<h<x<1\). Write \(u\sh v\) for the shuffle
product, the sum of all order-preserving interleavings counted with
multiplicity. Decomposing a product of simplices gives the shuffle
identity for the cut-off integrals.

To remove a terminal run \(X^j\) from \(uX^j\), with \(u\) ending
in a different letter, expand \(u\sh X^j\). Exactly one interleaving
has the full terminal run, and the other terms have shorter runs.
The pure run \(X^j\) has integral \((\log x-\log h)^j/j!\).
Solving for the unique interleaving and inducting on the word length
and then on \(j\) expresses each integral in terms of pure runs and
words ending in a nonzero letter. The lower-cutoff estimate gives a
polynomial expansion in \(\log h\) with error
\(O(h(1+|\log h|)^m)\) for some \(m\), uniformly for \(x\) in compact
subintervals of \((0,1)\). Write \(\ct\) for the constant coefficient
in the indicated endpoint logarithm. Taking \(\ct_{h=0}\) defines
\(I_x\) with tangent \(+1\) at zero, and \(I_x(X^j)=(\log x)^j/j!\).

After removing terminal runs as above, remove an initial run
\(U^i\) by expanding \(U^i\sh v\), with \(v\) starting in a letter
other than \(U\). Shuffling with \(U^i\) preserves the condition that
the last letter differs from \(X\). The pure \(U^i\) integral is
\((\log(1-x))^i/i!\). The upper-cutoff estimate on the admissible
words, together with \(\log x=O(1-x)\), gives a polynomial in
\(\log(1-x)\) up to an error \(O((1-x)(1+|\log(1-x)|)^m)\).
Its constant term defines \(I\) with tangent \(-1\) at one.
Both regularizations preserve shuffle. The constant term of a
product of polynomials in a logarithm is the product of the
constant terms, and the cutoff errors vanish even after
multiplication by any power of the logarithm.

At \(x=0\) a word ending in a nonzero letter is \(O(x)\). The
innermost integral is \(O(x)\) because its form is bounded near
zero, and integrating an \(O(t)\) function against any of the
three forms preserves the \(O(x)\) bound. The terminal-run
decomposition therefore gives a zero constant at zero for any
nonempty word, including \(X^j\) whose value is a pure logarithm.
In particular,
\[
 \ct_{x=0} I_x(q)=0\quad(q\ne\emp),\qquad
 \ct_{x=1} I_x(q)=I(q).
\]
At \(x=1\) the pure runs \(X^j,U^j\) have zero constant term for
\(j>0\). At the level of regularized values each run removal now
solves for a term with coefficient \(1\) using only integer shuffle
multiplicities. Thus \(I(q)\in\E_k\) for every fixed word \(q\) of
length \(k\). The shuffle identity also gives
\begin{equation}\label{eq:product}
 \E_j\,\E_k\subseteq \E_{j+k},\qquad \E_0=R.
\end{equation}

\begin{lemma}\label{lem:even}
For \(q\) a word of positive length \(k\) in \(X,U\), one has
\(I(q)\in2\E_k\).
\end{lemma}
\begin{proof}
Run removal stays in \(X,U\), so take an admissible word. It starts
with \(X\) and ends with \(U\). Pulling back by \(t=y^2\) replaces
\(X\) by \(2X\) and \(U\) by \(U+V\). Every resulting integral is
admissible and carries a factor of two. This is the distribution
calculation of \cite[Definition~2.12 and Lemma~2.14]{HS}.
\end{proof}

\subsection{The three kinds of values}\label{sec:values}
For a letter \(P\) write
\(q_{\s}(P)=X^{s_1-1}P\cdots X^{s_d-1}P\).
Equation~\eqref{eq:dictionary} gives
\(\Li_{\s}(-1)=(-1)^d I(q_{\s}(V))\).
On \(0<u<1/2\) denote the letters of \(\dd u/u,\dd u/(u-1)\)
by \(X,Y\). The geometric expansion used in \eqref{eq:dictionary}
gives \(\Li_{\s}(\half)\) as \((-1)^d\) times the integral of
\(q_{\s}(Y)\) on that interval. Under \(u=t/(1+t)\) we have
\begin{equation}\label{eq:pullback}
 \frac{\dd u}{u}=\frac{\dd t}{t}-\frac{\dd t}{1+t},
 \qquad
 \frac{\dd u}{u-1}=-\frac{\dd t}{1+t}.
\end{equation}
Consequently \(\Li_{\s}(\half)\) is \((-1)^d\) times the integral of
\(q_{\s}(Y)\) with \(X\mapsto X-V,\ Y\mapsto -V\). Every resulting
word ends in \(V\). The substitution also preserves the tangent at
zero. Finally, partitioning the weak sum according to its equalities
gives
\begin{equation}\label{eq:mergers}
 \Le_{\s}(-1)=\sum_{\mathbf t\preceq\s}\Li_{\mathbf t}(-1),
\end{equation}
where \(\mathbf t\preceq\s\) means that any subset of the commas
has been replaced by addition \cite[(6)]{Zlobin}. The partial sums
of a coarsening determine which commas remain, since all parts
of \(\s\) are positive. The identity holds at each finite outer
cutoff and gives convergence of the weak values from that of the
strict values. Thus all three kinds of values belong to \(\E_w\)
for every composition of \(w\).

\section{Confluence modulo two}\label{sec:confluence}

To prove Theorem~\ref{thm:main}, we derive the required case of
Hirose and Sato's confluence formula
\cite[Definitions~2.19--2.25 and Theorem~2.26]{HS}. We first
differentiate an integral with moving poles to express the
derivative in terms of shorter integrals. Solving this equation
requires the constant at zero, which we compute for each alphabet.

\subsection{Deletion of a letter}
Let \(0<z<1\). For an integral from \(0\) to \(z\), take all pole
labels of the word \(u\) from one of the alphabets
\[
 \mathcal A_1=\{0,-1,z\},\qquad
 \mathcal A_2=\{0,-1,-z^2\}.
\]
The empty word is admissible, and a nonempty word is admissible if
its first label differs from \(z\) and its last from \(0\). Let
\(F_u(z)\) be the integral with these moving labels, using the
outermost-first convention of Section~\ref{sec:words}. Extend \(F\)
linearly to sums of words and set \(F_{\emp}(z)=1\). Let \(u(1)\)
be the fixed word obtained by setting \(z=1\). Write a nonempty word as
\(u=e_{a_1}^{m_1}\cdots e_{a_r}^{m_r}\) in maximal runs of equal
labels. Set \(a_0=z,\ a_{r+1}=0\), and let \(u_i^-\) denote the
word with the \(i\)-th run shortened by one letter. For a nonzero
rational function of \(z\), let \(\ord_{z=c}\) mean the multiplicity
of a zero at \(c\), or minus the order of its pole at \(c\). For
\(c=0,1,-1\) set
\begin{equation}\label{eq:delete}
 \partial_c u=\sum_{i=1}^r
 \ord_{z=c}\!\left(\frac{a_i-a_{i-1}}{a_i-a_{i+1}}\right)u_i^- .
\end{equation}
The reversed word order interchanges the neighbors in the ratio of
\cite[Definition~2.21]{HS}. Extend linearly, with
\(\partial_c\emp=0\). A deletion exposing \(z\) at the front or \(0\)
at the back has identical neighboring labels and coefficient zero.
Thus the result is a sum of admissible words, including the empty word.

\begin{lemma}\label{lem:diff}
The integral satisfies the differential equation
\begin{equation}\label{eq:diff}
 \frac{\dd}{\dd z}F_u(z)=
 \sum_{c\in\{0,1,-1\}}\frac{F_{\partial_c u}(z)}{z-c}.
\end{equation}
\end{lemma}
\begin{proof}
Scale the integration variables by \(z\), so the labels become
\(b_i=a_i/z\), with \(b_0=1\) and \(b_{r+1}=0\). One may first
integrate over the scaled interval \(h<t<1-h\), with fixed
\(h>0\).
For a factor \((t-b)^{-1}\), differentiation in \(z\) acts as
\(-b'\partial_t\). Integration by parts combines the two boundary
terms at a common face of adjacent variables. For successive labels
\(b,d\), in that order, the combined factor on the face is
\[
 \frac{b'-d'}{(t-b)(t-d)}
 =\frac{b'-d'}{b-d}
   \left(\frac1{t-b}-\frac1{t-d}\right)
 \quad(b\ne d).
\]
The two terms delete the right and left letters, respectively.
Equal labels give zero before partial fractions. The two exterior
faces give \( (\log|1-h-b_1|)'\) and \(-(\log|h-b_r|)'\) on
deleting the first and last letter. Replacing these by their
limits \( (\log|1-b_1|)'\) and \(-(\log|b_r|)'\) costs \(O(h)\)
times cut-off integrals that grow at most as powers of
\(|\log h|\). The error tends to zero. With these replacements
a run contributes once, with multiplier
\[
 \frac{\dd}{\dd z}\log\left|
 \frac{b_i-b_{i-1}}{b_i-b_{i+1}}\right|
 =\frac{\dd}{\dd z}\log\left|
 \frac{a_i-a_{i-1}}{a_i-a_{i+1}}\right|.
\]
The multiplier vanishes identically if deletion exposes a singular
endpoint. Every other shortened word converges as \(h\) tends to
zero. The scaled labels \(0,1\) are constant and their derivatives
contribute zero. On a compact subinterval in \(z\), the remaining
forms and their derivatives are bounded because their poles stay
away from \([0,1]\). The differentiated integrand thus has the same
endpoint majorant as the undifferentiated word. This justifies
differentiation under the integral and passage to the limit.
The differences in the last ratio factor into powers of
\(z,z-1,z+1\) and nonzero constants. Taking logarithmic derivatives
gives \eqref{eq:diff} as in \cite[(2.5)]{HS}.
\end{proof}

\subsection{The constant at zero}
For an admissible word \(u\), put \(K(u)=\ct_{z=0}F_u(z)\) in the
polynomial expansion in \(\log z\) justified below. Extend \(K\)
linearly and set \(K(\emp)=1\).
\begin{lemma}\label{lem:constant}
For admissible \(u\) of length \(k>0\) in either alphabet,
\(K(u)\) exists and belongs to \(2\E_k\).
\end{lemma}
\begin{proof}
For \(\mathcal A_1\) put \(t=zy\). The forms at \(0,z\) become
the forms at \(0,1\), and the form at \(-1\) becomes
\(z\,\dd y/(1+zy)\). Any word containing the latter form has
integral \(O(z)\). Indeed, replacing its absolute value by
\(z\,\dd y\) leaves the same bounds at the two endpoints of the
unit interval as for admissible words. All other words give constant
admissible integrals on \(X,U\), covered by Lemma~\ref{lem:even}.

For \(\mathcal A_2\) first omit the label \(-1\). The substitution
\(y=t/(t+z^2)\) yields
\begin{equation}\label{eq:scale}
 0<y<\frac1{1+z},\qquad
 \frac{\dd t}{t}=\frac{\dd y}{y}-\frac{\dd y}{y-1},\qquad
 \frac{\dd t}{t+z^2}=-\frac{\dd y}{y-1}.
\end{equation}
The integrals are integral combinations of \(I_{1/(1+z)}(q)\) on
\(X,U\). The last letter of each \(q\) is \(U\).
Here \(\log(1-1/(1+z))=\log z-\log(1+z)\). The shift
\(-\log(1+z)=O(z)\) changes any polynomial in \(\log z\) by \(o(1)\).
The constant term is therefore the regularized value \(I(q)\). Apply
Lemma~\ref{lem:even}. To include \(-1\), observe that
\[
 0\le \frac{t+z^2}{1+t}\le z\qquad(0\le t\le z).
\]
If \(-1\) occurs \(r\ge1\) times, replace these \(r\) forms by the
form at \(-z^2\). The original integral in absolute value is at
most \(z^r\) times the resulting integral with positive forms.
The latter grows at most polynomially in \(|\log z|\), so the
original integral tends to zero and has zero constant term.
\end{proof}

\subsection{Complete deletions}
Set \(C_w=\E_w/2\E_w\). Since \(R/2R=\F\), this quotient is a vector
space over \(\F\). A bar denotes the class in \(C_w\). Define
\(\bar I_w\) on the \(\F\)-vector space spanned by fixed words of
length \(w\) by \(\bar I_w(q)=\overline{I(q)}\) on each word.
In particular, reduction takes place in the module generated by the
values, before any extension of scalars to \(\Q\). For a string
\(\mathbf c=(c_1,\ldots,c_j)\in\{0,1,-1\}^j\) use the notation
\[
 \partial_{\mathbf c}u=\partial_{c_j}\cdots\partial_{c_1}u,
 \qquad e_{\mathbf c}=e_{c_1}\cdots e_{c_j}.
\]
The empty string acts by the identity. The first deletion is
recorded on the left. When \(j=|u|\), denote
the coefficient of the empty word in \(\partial_{\mathbf c}u\) by
\(d_{\mathbf c}(u)\).

\begin{proposition}[Confluence after reduction]\label{prop:confluence}
For every admissible moving word \(u\) of length \(w\) one has
\begin{equation}\label{eq:complete}
 \overline{I(u(1))}
   =\sum_{|\mathbf c|=w} (d_{\mathbf c}(u)\bmod 2)\,
                        \overline{I(e_{\mathbf c})}.
\end{equation}
\end{proposition}
\begin{proof}
Before reduction the identity for \(0<z<1\) is
\begin{equation}\label{eq:full}
 F_u(z)=\sum_{j=0}^w\ \sum_{|\mathbf c|=j}
             K(\partial_{\mathbf c}u)\, I_z(e_{\mathbf c}).
\end{equation}
Write \(S_u(z)\) for the right side. For the empty string the
summand is \(K(u)\). For a nonempty string, differentiating
\(I_z(e_{\mathbf c})\) strips its first letter and multiplies by
\(1/(z-c_1)\). To see this for words ending in \(X\), integrate
the identity for cut-off integrals between two interior points.
The lower-cutoff expansions are uniform on that compact interval,
so taking constant terms commutes with the integral. Grouping by
the first deletion now gives
\[
 S_u'(z)=\sum_{c\in\{0,1,-1\}}\frac{S_{\partial_c u}(z)}{z-c}.
\]
By induction on \(w\) the right side agrees with \eqref{eq:diff},
starting with \(S_{\emp}=F_{\emp}=1\). The constant of \(S_u\) at
zero is \(K(u)\) by Section~\ref{sec:words}, which also equals
the constant of \(F_u\) there. This fixes the integration constant
and proves \eqref{eq:full}.

As \(z\) tends to \(1\), scale the left-hand integral to the unit
interval. Its negative poles stay uniformly away from the interval,
the scaled labels \(0\) and \(1\) are fixed, and the word remains
admissible at both endpoints. The endpoint estimates therefore
give an integrable majorant, and the limit is \(I(u(1))\). Take the constant in
\(\log(1-z)\) on the right, replacing \(I_z\) by \(I\).
For \(j<w\), Lemma~\ref{lem:constant} and \eqref{eq:product}
put the whole summand in \(2\E_w\). For \(j=w\) the constant is
\(d_{\mathbf c}(u)\). This proves \eqref{eq:complete}.
\end{proof}

Define homogeneous noncommutative polynomials
\begin{equation}\label{eq:series}
 J_w(X,U,V)=\sum_{|q|=w}\overline{I(q)}\,q,\qquad
 N_w(X,V)=J_w(X,0,V).
\end{equation}
These have vector coefficients. Multiplications of words take place
in a free associative algebra over \(\F\), and \(C_w\) is used only
as a vector space.

\begin{corollary}[Hirose--Sato's first reduction]\label{cor:first}
The coefficients of \(N_w\) span \(C_w\).
\end{corollary}
\begin{proof}
The admissible fixed-word coefficients generate \(C_w\) by
\eqref{eq:dictionary}. In each such word replace the label \(1\) by \(z\).
The resulting word in \(\mathcal A_1\) is admissible. Every nonzero
difference between distinct labels or endpoints is, up to sign,
\(1,z\) or \(1+z\). Thus \(\partial_1=0\), and only \(X,V\) occur
on the right of \eqref{eq:complete}. This is
\cite[Lemma~3.3]{HS} at depth bound \(w\).
\end{proof}

\section{Two blocks for the strict values at minus one}\label{sec:blocks}

By Corollary~\ref{cor:first}, the coefficients of \(N_w\) span \(C_w\).
A second confluence calculation, with the moving pole \(-z^2\),
expresses \(N_w\) as a linear combination of products of two
blocks. Write \([P,Q]=PQ-QP\). The blocks \(V\) and
\([X,V]=XV+VX\) over \(\F\) have degrees \(1\) and \(2\), the two
allowed parts of the compositions.

\begin{proposition}\label{prop:blocks}
In the algebra of words on \(X,V\) one has
\begin{equation}\label{eq:blocks}
 N_w(X,V)\in C_w\otimes_{\F}\F\al{V,[X,V]}_w ,
\end{equation}
where \(\F\al{V,[X,V]}\) is the subalgebra of \(\F\al{X,V}\)
generated by \(V\) and \([X,V]\). The subscript selects total
degree \(w\).
\end{proposition}

\subsection{The transpose of deletion}
In \(\mathcal A_2\) use the letters \(X,A,D\) for \(0,-1,-z^2\),
respectively. The square makes the difference from \(0\) vanish to
order two, so its contribution to deletion is zero modulo two.
The difference between the two negative poles has simple zeros
at \(z=1\) and \(z=-1\), giving the only internal pair with odd
orders.

Reduce \eqref{eq:delete} modulo two. An edge between unequal
internal labels contributes the order of their difference to
deletion of either incident letter. The contributions from the two
ends of a run are added for the same shortened word. At an
integration endpoint only the incident letter of the word can be
deleted. The table gives the orders modulo two. Here \(z\) and
\(0_{\rm in}\) denote the outer and inner endpoints.
\[
\begin{array}{@{}llccc@{}}
 \toprule
 \text{Edge}&\text{Difference up to sign}&c=0&c=1&c=-1\\
 \midrule
 z,X & z &1&0&0\\
 z,A & 1+z &0&0&1\\
 z,D & z(1+z) &1&0&1\\
 X,A\ \text{or}\ A,0_{\rm in}&1&0&0&0\\
 X,D\ \text{or}\ D,0_{\rm in}&z^2&0&0&0\\
 A,D &1-z^2&0&1&1\\
 \bottomrule
\end{array}
\]
The three columns record orders at distinct points in characteristic
zero. We reduce the integers only after taking the orders.

Define \(\partial_c\) over \(\F\) on all words in \(X,A,D\) by this
edge rule, giving equal edges zero contribution. This includes
the edge \(X,0_{\rm in}\) on words ending in \(X\). On admissible
words the maps agree with \eqref{eq:delete} modulo two. Let \(O_c\)
be the transpose in the word basis, so the coefficient of \(u\)
in \(O_c(v)\) is the coefficient of \(v\) in \(\partial_c u\).

In the transpose the outer edges insert a letter on the left.
Set \(T=X+D\) and \(S=A+D\), the sums of outer insertions at
\(c=0,-1\). With \(M_P\) denoting left multiplication by \(P\),
the outer edges give \(M_T,0,M_S\) for \(c=0,1,-1\), respectively.
The inner edges contribute zero. For the pair \(A,D\),
a surviving \(A\) or \(D\) can be replaced by either \(AD\) or \(DA\).
Each insertion counts once for its edge, even when two insertions
give the same word. Summing over the position of the surviving
letter gives the derivation \(\delta\) for concatenation with
\[
 \delta X=0,\qquad \delta A=[A,D],\qquad \delta D=[D,A].
\]
The resulting operators are
\[
 O_0=M_T,\qquad O_1=\delta,\qquad O_{-1}=M_S+\delta .
\]
Write \(1\) for the empty word. Products of operators act by
composition with the rightmost operator first. Transposing
reverses this order, so for an admissible word \(u\) of length \(w\)
the coefficient of \(u\) in \(O_{c_1}\cdots O_{c_w}(1)\) is
\(d_{\mathbf c}(u)\bmod 2\). Both \(A,D\) specialize to \(V\), so
the coefficient of \(u\) in \(N_w(X,S)\) is \(\overline{I(u(1))}\).
Replace \(X,U,V\) in \(J_w\) by \(O_0,O_1,O_{-1}\), respectively.
For words ending in \(A\) or \(D\), Proposition~\ref{prop:confluence}
gives equality of coefficients in
\begin{equation}\label{eq:operator}
 N_w(X,S)=J_w\bigl(M_T,\delta,M_S+\delta\bigr)(1).
\end{equation}

\subsection{Words ending in a zero pole}
The final substitution \(D=X,\ A=V+X\) sets \(T=0\) and \(S=V\).
For this substitution we need \eqref{eq:operator} as a polynomial
identity, including the coefficients of words ending in \(X\).
Using the edge rule on all words, let
\(d_{\mathbf c}(u)\in\F\) be the coefficient of the empty word after
the deletions. Record the coefficients in the polynomial
\[
 \Phi(u)=\sum_{|\mathbf c|=|u|}d_{\mathbf c}(u)e_{\mathbf c},
 \qquad \Phi(\emp)=1 .
\]
Extend \(\Phi\) by linearity.

\begin{lemma}\label{lem:shuffle}
One has \(\Phi(u\sh v)=\Phi(u)\sh\Phi(v)\).
\end{lemma}
\begin{proof}
Define the coproduct \(\Delta\) as the algebra map with
\(\Delta P=P\otimes1+1\otimes P\) for each letter \(P\).
Its terms select a subword and its complementary subword, so
\(\Delta\) is dual to shuffle. An element with the same coproduct
formula as a letter is called primitive.
Each \(O_c\) satisfies
\[
 \Delta O_c=(O_c\otimes{\rm id}+{\rm id}\otimes O_c)\Delta .
\]
For \(M_T,M_S\) this follows by multiplying by \(\Delta T,\Delta S\).
For \(\delta\) it holds on letters because a commutator of primitive
elements is primitive. The mixed commutators vanish, since
\(P\otimes 1\) commutes with \(1\otimes Q\). Both sides then apply
the derivation rule with respect to \(\Delta\), extending the identity
to every word.
Transposing gives
\(\partial_c(u\sh v)=(\partial_c u)\sh v+u\sh(\partial_c v)\).
For a nonempty \(u\), recording the first deletion gives
\(\Phi(u)=\sum_c e_c\Phi(\partial_c u)\).
For two nonempty words, induction on total length gives
\[
 \Phi(u\sh v)=
 \sum_c e_c\bigl(
      \Phi(\partial_c u)\sh\Phi(v)+\Phi(u)\sh\Phi(\partial_c v)
      \bigr).
\]
This is the shuffle recursion for \(\Phi(u)\sh\Phi(v)\), with the
first letter coming from either factor. The empty word is the base
case.
\end{proof}

Let \(\sigma\) replace each of \(A,D\) by \(V\) and fix \(X\).
For input words \(u\) of length \(w\), the two sides of
\eqref{eq:operator} give \(\bar I_w(\sigma(u))\) and
\(\bar I_w(\Phi(u))\) as their coefficients at \(u\).
Only the outer edge contributes on a pure run, giving
\(\Phi(X^j)=X^j\). The two coefficient maps both vanish on
\(v\sh X^j\) with \(j>0\). For the first map, letter substitution
preserves shuffles. For the second, use Lemma~\ref{lem:shuffle}.
In both cases the ordinary shuffle identity and \(I(X^j)=0\)
give the vanishing before reduction on a shuffle with \(X^j\).
Thus the maps agree on pure runs and on all words ending in
\(A\) or \(D\). For every other word \(vX^j\), take \(v\) ending in
\(A\) or \(D\) and \(j>0\). The shuffle \(v\sh X^j\) contains
\(vX^j\) exactly once, when all inserted \(X\)'s follow \(v\).
Every other term has a shorter terminal run. Both maps vanish
on the shuffle, so induction on \(j\) gives equality at \(vX^j\).
This proves \eqref{eq:operator} on all words.

\begin{proof}[Proof of Proposition~\ref{prop:blocks}]
The subalgebra \(\F\al{T,S,[D,S]}\) is stable under left multiplication
by \(T\) and \(S\). For the derivation, \(\delta D=[D,A]=[D,S]\)
and \(\delta S=[A,D]+[D,A]=0\), giving
\[
 \delta T=[D,S],\qquad \delta S=0,\qquad
 \delta[D,S]=[[D,S],S].
\]
Starting from \(1\), the right side of \eqref{eq:operator} therefore
uses only these blocks. After applying the operators, substitute
\(D=X,\ A=V+X\). Then \(T=0,\ S=V,\ [D,S]=[X,V]\).
The left side becomes \(N_w(X,V)\), proving \eqref{eq:blocks}.
\end{proof}

\section{The coefficient matrices and the lift}\label{sec:matrices}

Put \(B=[X,V]\). For \(\mathbf t\in B_w\), let \(P_{\mathbf t}\)
be the product obtained by replacing \(1\) by \(V\) and \(2\) by
\(B\), in order. Write \(b(\mathbf t)\) for the number of twos.
By Proposition~\ref{prop:blocks} there are vectors
\(\lambda_{\mathbf t}\in C_w\) with
\begin{equation}\label{eq:lambda}
 N_w=\sum_{\mathbf t\in B_w}\lambda_{\mathbf t}P_{\mathbf t}.
\end{equation}
Every coefficient of \(N_w\) is a sum of these vectors, so they span
\(C_w\) by Corollary~\ref{cor:first}.

For a word \(q\) and a polynomial \(P\), write \([q]P\) for the
coefficient of \(q\) in \(P\). If \(P\) is a polynomial in \(X,V\),
write \(P(X',V')\) for the simultaneous substitution of \(X',V'\)
for \(X,V\), respectively. Let \(\pi_V\) be the projection onto
words ending in \(V\).
Define three \(f_w\times f_w\) matrices over \(\F\), with row
\(\s\in B_w\) and column \(\mathbf t\in B_w\), by
\begin{equation}\label{eq:matrices}
 \begin{aligned}
 A^-_{\s,\mathbf t}   &= [q_{\s}(V)]P_{\mathbf t}(X,V),\\
 A^h_{\s,\mathbf t}   &= [q_{\s}(Y)]P_{\mathbf t}(X,X+Y),\\
 A^\star_{\s,\mathbf t}&= [q_{\s}(V)](\pi_V P_{\mathbf t})(X+V,V).
 \end{aligned}
\end{equation}
In the third matrix, projection precedes substitution. Order the
row and column indices \(\mathbf a\in B_w\) by increasing
\(b(\mathbf a)\), using the lexicographic order of \(q_{\mathbf a}(V)\)
with \(X<V\) to break ties. For the words at \(1/2\) use \(X<Y\).
Let \(\lambda=(\lambda_{\mathbf t})_{\mathbf t\in B_w}\) be the column
in this order. We show that multiplying by these matrices gives
the three lists reduced modulo two. Inverting the matrices then
expresses each \(\lambda_{\mathbf t}\) in each of the lists.

\subsection{The strict values at minus one}
By \eqref{eq:dictionary} the column \(A^-\lambda\) consists of the
classes of \(\Li_{\s}(-1)\), since the signs \((-1)^d\) disappear.
Every monomial in \(P_{\mathbf t}\) has \(b(\mathbf t)\) letters \(X\).
The least monomial chooses \(XV\) in every \(B=XV+VX\), giving
\(q_{\mathbf t}(V)\). Each factor has fixed length, so this
monomial occurs once. The word determines \(\mathbf t\) uniquely,
since the blocks \(V,XV\) start in different letters.
Thus \(A^-\) is block diagonal, with lower unitriangular
blocks \(D_b\) at each \(b\).

\subsection{The strict values at one half}
Let \(\theta\) denote the pullback in \eqref{eq:pullback} on words,
given by \(\theta(X)=X-V,\ \theta(Y)=-V\) and extended by
concatenation. Before reduction put
\(\widehat N_w(X,V)=\sum_{|q|=w,\ q\text{ on }X,V} I(q)\,q\).
For a word \(q\) on \(X,Y\), the coefficient at \(q\) in
\(\widehat N_w(X,-X-Y)\) is \(I(\theta(q))\). In fact a fixed-word
letter \(X\) occurs only in \(\theta(X)\), with coefficient \(1\),
while \(V\) occurs in both \(\theta(X)\) and \(\theta(Y)\), with
coefficient \(-1\). These coefficients multiply along the word.
In the row \(q_{\s}(Y)\) this gives
\((-1)^d\Li_{\s}(\half)\). Reducing modulo two shows that
\(A^h\lambda\) consists of the classes of \(\Li_{\s}(\half)\).
The blocks after reduction are \(X+Y\) and \([X,X+Y]=[X,Y]\).
Every monomial has at least \(b(\mathbf t)\) copies of \(X\).
Equality requires choosing \(Y\) at every one-letter block, giving
exactly \(P_{\mathbf t}(X,Y)\) in that component. Renaming \(V\)
as \(Y\) in the strict negative matrix therefore identifies the
diagonal blocks of the block lower triangular \(A^h\) with \(D_b\).

\subsection{The weak values at minus one}
In \(q_{\s}(V)\) merging two adjacent parts changes their separating
\(V\) to \(X\). The final \(V\) stays in place. Let \(q_J\)
be the word obtained from \(q=q_{\s}(V)\) by making this replacement
at the positions in a subset \(J\) of the separators. The sign of
each strict term is \(1\) after reduction, so \eqref{eq:mergers}
gives \(\overline{\Le_{\s}(-1)}=\sum_J\bar I_w(q_J)\).
After projecting to words ending in \(V\), a source word can
contribute to \([q]\) under \(X\mapsto X+V\) exactly when it is
one of the \(q_J\). At each position where a separator was removed
the source \(X\) supplies the target \(V\). This proves the claimed
coefficient identity for \(A^\star\lambda\).

The substitution fixes both \(V\) and \(B\), since \([X+V,V]=B\).
For a product \(P\) of the two blocks, including the empty product,
\[
 (\pi_V(PV))(X+V,V)=PV,\qquad
 (\pi_V(PB))(X+V,V)=P(XV+VV).
\]
In the second formula projection keeps \(PXV\) and discards \(PVX\).
The term \(PVV\) has one fewer \(X\). The part with the original
number of \(X\)'s gives exactly the rows of \(A^-\), since every
row word ends in \(V\). Thus \(A^\star\) is block upper triangular
with diagonal blocks \(D_b\).

\begin{example}[Weight three]\label{ex:three}
The order is \((1,1,1),(2,1),(1,2)\) and the columns come from
\(V^3,BV,VB\). Formula~\eqref{eq:matrices} reads
\[
 A^-=\begin{pmatrix}1&0&0\\0&1&0\\0&1&1\end{pmatrix},\qquad
 A^h=\begin{pmatrix}1&0&0\\1&1&0\\1&1&1\end{pmatrix},\qquad
 A^\star=\begin{pmatrix}1&0&1\\0&1&0\\0&1&1\end{pmatrix}.
\]
In the half series the word \(XXY\) gives the row \((1,0,1)\),
the sum of the three rows of \(A^h\). Thus
\[
 \Li_3(\half)\equiv
 \Li_{1,1,1}(\half)+\Li_{2,1}(\half)+\Li_{1,2}(\half)
 \pmod{2\E_3}.
\]
\end{example}

\begin{samepage}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Each of the three matrices has determinant one in \(\F\).
Consequently its list spans \(C_w\), since the vectors in
\eqref{eq:lambda} do. Fix one list and let \(H\subseteq\E_w\)
be its \(R\)-span. We have \(\E_w=H+2\E_w\).
Take a column \(g\) of the finitely many generators
\eqref{eq:euler}. For each \(g_i\) choose an \(h_i\in H\) with the
same class modulo \(2\E_w\). Expressing \((g_i-h_i)/2\) in the
generators gives \(g=h+2Mg\) with \(M\) over \(R\). The determinant
of \(\mathrm{Id}-2M\) is \(1\) modulo \(2R\), hence a unit of
\(R\). The adjugate formula puts every entry of
\(g=(\mathrm{Id}-2M)^{-1}h\) in \(H\). Thus \(H=\E_w\) for each
list, as in Nakayama's lemma.
\end{proof}
\end{samepage}

\section{Motivic and numerical bases}\label{sec:bases}

\subsection{The motivic module}
Use the motivic iterated integrals \(I^\mm(q)\) of
\cite[\S4.2 and \S7]{HS}, on the same straight interval with the
same unit tangents, in the ring of effective motivic periods.
The period map evaluates \(I^\mm(q)\) as \(I(q)\).
Define \(\mathcal E_w\) as the \(R\)-span of the motivic lifts of
\eqref{eq:euler} given by \eqref{eq:dictionary} with \(I^\mm\).
Define the half values by the pullback \eqref{eq:pullback} and the
weak values by \eqref{eq:mergers}, again with motivic integrals.
Their periods are the numbers in Section~\ref{sec:words}.

\begin{corollary}[Motivic bases]\label{cor:motivic}
For every \(w\ge1\) the motivic lifts of each family in
\eqref{eq:three} form an \(R\)-basis of \(\mathcal E_w\).
\end{corollary}
\begin{proof}
The unit tangent at zero gives \(I^\mm(X)=\log^\mm(1)=0\).
Under \(t\mapsto1-t\) the form \(U\) becomes the form \(X\) on
the reversed path, so \(I^\mm(U)=-I^\mm(X)=0\) with the stated
unit tangents. Motivic shuffle gives vanishing on their pure runs,
so the integer run removal from
Section~\ref{sec:words} gives \(I^\mm(q)\in\mathcal E_{|q|}\) and
the motivic analogue of \eqref{eq:product}.
Both moving alphabets in Section~\ref{sec:confluence} are covered
by Hirose and Sato's motivic confluence
\cite[Theorem~6.21 and Proposition~7.2]{HS}. Their space \(B\) of
admissible words allows the outer label \(0\). At the moving endpoint
the excluded outer label is \(z\), as in \cite[Lemma~7.1]{HS}.
Let \(\rho\) denote their word map for
the constant at \(z=0\), and \(\reg_{\sh}\) their shuffle projection
to admissible fixed words \cite[Definitions~2.10 and~2.19]{HS}.
The projection preserves evaluation by \(I^\mm\) because the
regularized pure runs vanish. In our reversed word order their
Definitions~2.22--2.25 give
\[
 I^\mm(u(1))=
 \sum_{j=0}^w\ \sum_{|\mathbf c|=j}
 I^\mm\bigl(\rho(\partial_{\mathbf c}u)
                  \sh \reg_{\sh}(e_{\mathbf c})\bigr).
\]
Here \(\rho(\emp)=1\). For \(j<w\), the word combination
\(\partial_{\mathbf c}u\) has length \(w-j>0\), so its image under
\(\rho\) is twice an integral combination of admissible words by
\cite[Definitions~2.13 and~2.19, (2.3)]{HS}. Its contribution
belongs to \(2\mathcal E_w\) by motivic shuffle. For \(j=w\) the
contribution is \(d_{\mathbf c}(u)I^\mm(e_{\mathbf c})\).
Consequently \eqref{eq:complete} holds in
\(\mathcal E_w/2\mathcal E_w\).
Corollary~\ref{cor:first}, the two-block argument, the three matrices
and the lift apply verbatim.

Deligne's level-two dimension formula
\cite[(7.1), p.~54]{HS} gives dimension \(f_w\) for the rational span
of all weight-\(w\) motivic word coefficients. Run removal identifies
this space with \(\Q\,\mathcal E_w\). Deligne's description has
one generator per Lyndon word in the positive odd integers and
one additional generator of weight two \cite[\S7]{Deligne}.
Unique factorization into nonincreasing Lyndon words counts
monomials in the odd-word generators by all words on this alphabet.
The resulting dimension series is
\begin{equation}\label{eq:hilbert}
 \frac1{1-t^2}\,\frac1{1-(t+t^3+t^5+\cdots)}
 =\frac1{1-t-t^2}=\sum_{w\ge0}f_w t^w .
\end{equation}
Each generating list has \(f_w\) entries, so it is independent over
\(\Q\) and hence over \(R\).
\end{proof}

\subsection{The comparison inputs}\label{sec:comparison}
The generators of \(E_w\) have motivic lifts by construction. To
deduce the numerical bases from Corollary~\ref{cor:motivic}, it
suffices to prove that the period map on \(\Q\,\mathcal E_w\) is
injective. Finite-path comparison uses the following two inputs.

\smallskip
\noindent\textbf{(M) Period orbit bound}
\cite[Theorem~7.3, p.~41, and \S\S5.3, 8.1]{Orbit}.
The presentations of \S8.1 use subquotients of finite sums of tensor
products of Tate objects and the cohomology of smooth quasi-projective
varieties or pairs with a smooth divisor. The presenting subobjects
and maps correspond under comparison in the rational mixed Hodge,
filtered algebraic de Rham and arithmetic \(2\)-adic realizations.
For a system with such a presentation at a number field point, let
\(c\) be its Betti to de Rham comparison matrix in rational Betti and
algebraic de Rham bases. In these Betti coordinates the identity
component of the Zariski closure of the \(2\)-adic Galois image
descends to a group \(G\) over \(\Q\). Any polynomial over
\(\overline{\Q}\) vanishing at \(c^{-1}\) vanishes on \(G(\C)c^{-1}\).

\smallskip
\begin{samepage}
\noindent\textbf{(Z) Realization and integral extensions}
\cite[Lemma~3.1, p.~7, and Appendix~A]{Odd}.
Over a number field \(K\), the \(p\)-adic \'etale realization of
rational mixed Tate motives is an exact tensor functor to continuous
\(p\)-adic representations of \(\operatorname{Gal}(\overline K/K)\).
Its underlying fiber functor is the Betti functor extended to
\(\Q_p\). Comparison for finite diagrams of cochains of smooth
separated schemes of finite type agrees with that for singular and
\'etale cochains before totalization. An extension of \(\Q(0)\) by
\(\Q(n)\), \(n\ge1\), from \(a\in H^1_{\rm mot}(K,\Z(n))\) has a
realized lift in \(H^1(K,\Z_p(n))\) reducing to the \'etale image
of \(a\bmod p^j\) for every \(j\ge1\). The integral Betti Tate
generator gives a \(\Z_p\)-basis under comparison. Here
\(H^1_{\rm mot}\) denotes motivic cohomology and \(H^1(K,-)\)
denotes continuous Galois cohomology. We use \(p=2\).\par
\end{samepage}

\smallskip
We apply the finite-path comparison to one path object in each
weight.

\begin{proposition}[Period comparison in weight \(w\)]\label{prop:real}
Assume \textup{(M)} and \textup{(Z)}. For every \(w\ge1\), the period
map is an isomorphism \(\Q\,\mathcal E_w\to E_w\).
\end{proposition}
\begin{proof}
Take \(Y=\mathbb A^1\setminus\{0,1,-1\}\) and the unipotent path
torsor on \(Y\) from the tangent \(+1\) at zero to the tangent
\(-1\) at one. Use the space of its coordinate functions through
word length \(w\), together with the Tate line \(\Q(-1)\).
Work over \(\Q(i)\) as in \cite[\S3.2]{Liang}. Extension from
\(\Q\) is fully faithful on mixed Tate motives with image closed
under subobjects \cite[\S2.16]{DG}, so it identifies the tensor
category generated by these objects over \(\Q\) with the one
generated by their extensions.

Liang's finite-path comparison under (M) and (Z) applies to these
objects, including both tangential endpoints
\cite[Proposition~3.1, p.~10, and Appendix~A]{Liang}.
Appendix~A of that revision supplies the compatible presentation
for this path object and the Tate line. The proposition gives
injectivity of evaluation at the comparison point on the coordinate
ring of the torsor of tensor isomorphisms between the graded and
Betti fiber functors of the generated category. On this torsor a
de Rham word \(q\) and the Betti functional of evaluation along
the straight path give the matrix coefficient \(I^\mm(q)\).
Evaluation at the comparison point gives \(I(q)\).
Thus comparison is injective on \(\Q\,\mathcal E_w\), which is
spanned by these coefficients. The map is surjective onto \(E_w\)
since each generator in \eqref{eq:euler} has the motivic lift in
\eqref{eq:dictionary}.
\end{proof}

\section*{AI Use Statement}
The author used OpenAI Codex to generate and check written proof
drafts, write formal proofs, review the literature, perform
exact-arithmetic checks, and draft, revise, and format the manuscript.


\begin{thebibliography}{23}

\bibitem{BBV}
J.~Bl\"umlein, D.~J. Broadhurst and J.~A.~M. Vermaseren,
\emph{The multiple zeta value data mine},
Comput. Phys. Commun. \textbf{181} (2010), 582--625.
\arxiv{0907.2557v2}.

\bibitem{BBVtables}
J.~Bl\"umlein, D.~J. Broadhurst and J.~A.~M. Vermaseren,
\href{https://www.nikhef.nl/~form/datamine/datamine.html}{\emph{The Multiple Zeta Value Data Mine}},
\href{https://www.nikhef.nl/~form/datamine/alternating/rational/alldepth/alldepth.html}{complete rational Euler sum tables}.

\bibitem{Broadhurst}
D.~J. Broadhurst,
\emph{On the enumeration of irreducible \(k\)-fold Euler sums and their
roles in knot theory and field theory},
\arxiv{hep-th/9604128v1}, 1996.

\bibitem{Brown}
F.~Brown, \emph{Mixed Tate motives over \(\Z\)},
Ann. of Math. (2) \textbf{175} (2012), 949--976.
\arxiv{1102.1312v1}.

\bibitem{Charlton}
S.~Charlton, \emph{On motivic multiple \(t\) values, Saha's basis
conjecture, and generators of alternating MZV's},
\arxiv{2112.14613v1}, 2021.

\bibitem{ConradZhao}
M.~Conrad and J.~Zhao, \emph{Integral structures of multiple
polylogarithms at roots of unity}, preprint, 2009.
\href{https://www.academia.edu/108934011/Integral_Structures_of_Multiple_Polylogarithms_at_Roots_of_Unity}{Manuscript}.

\bibitem{Deligne}
P.~Deligne, \emph{Le groupe fondamental unipotent motivique de
\(\mathbb G_m-\mu_N\), pour \(N=2,3,4,6\) ou \(8\)},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{112} (2010), 101--141.
\href{https://doi.org/10.1007/s10240-010-0027-6}{doi:10.1007/s10240-010-0027-6}.

\bibitem{DG}
P.~Deligne and A.~B. Goncharov, \emph{Groupes fondamentaux
motiviques de Tate mixte},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{38} (2005), 1--56.
\href{https://doi.org/10.1016/j.ansens.2004.11.001}{doi:10.1016/j.ansens.2004.11.001}.

\bibitem{Glanois}
C.~Glanois, \emph{Motivic unipotent fundamental groupoid of
\(\mathbb G_m\setminus\mu_N\) for \(N=2,3,4,6,8\) and Galois descents},
J.~Number Theory \textbf{160} (2016), 334--384.
\arxiv{1411.4947v2}.

\bibitem{Goel}
D.~Goel, \emph{Catalan's constant and its cousins are transcendental},
preprint, version 1.03, 13 December 2026.
\href{https://doi.org/10.5281/zenodo.25148297}{doi:10.5281/zenodo.25148297}.

\bibitem{GoelMT}
D.~Goel, \emph{Grothendieck's (1966) period conjecture holds for mixed
Tate motives over every number field}, preprint, version 1.04, 2026.
\href{https://doi.org/10.5281/zenodo.25141986}{doi:10.5281/zenodo.25141986}.

\bibitem{Hirose}
M.~Hirose, \emph{Confluence relations, Hoffman basis over
\(\Z_{(2)}\), and the Deligne--Drinfeld conjecture},
\arxiv{2610.23719v1}, 2026.

\bibitem{HS}
M.~Hirose and N.~Sato, \emph{The motivic Galois group of mixed Tate
motives over \(\Z[1/2]\) and its action on the fundamental group of
\(\mathbb P^1\setminus\{0,\pm1,\infty\}\)},
\arxiv{2007.04288v2}, 2022.

\bibitem{Liang}
H.~Liang, \emph{Depth, weight, and algebraic independence of multiple
polylogarithm values}, preprint, 13 December 2026.
\href{https://github.com/lhprojects/OneMoreLemma/blob/1483bde2256dc074a295dcde834e17a718a8f2c8/PolylogDepth/paper/multiple-polylogarithms-depth-and-weight.pdf}{Revision \texttt{1483bde}}.

\bibitem{LiangCounterexample}
Liang Hao, \emph{Counterexamples to completeness conjectures
for alternating multiple zeta values}, companion manuscript,
16 December 2026.

\bibitem{LiangSigned}
H.~Liang, \emph{Depth, weight, and algebraic independence of multiple
polylogarithm values}, working manuscript, 15 December 2026.

\bibitem{Machida}
W.~Machida, \emph{New Hoffman-type generators for alternating multiple
zeta values}, \arxiv{2610.11521v2}, 2026.

\bibitem{Odd}
OpenAI, \oaipaper{Algebraic-independence-of-odd-zeta-values}{Algebraic
independence of odd zeta values}, preprint, 9 December 2026.

\bibitem{Orbit}
OpenAI, \oaipaper{Monodromy-and-algebraic-relations-among-periods}{Monodromy
and algebraic relations among periods}, preprint, 9 December 2026.

\bibitem{Zhao2}
J.~Zhao, \emph{Double shuffle relations of Euler sums},
\arxiv{0705.2267v2}, 29 May 2007.

\bibitem{Zhao}
J.~Zhao, \emph{Double shuffle relations of Euler sums},
\arxiv{0705.2267v5}, 23 July 2007.

\bibitem{Zhao24}
J.~Zhao, \emph{Finite and symmetric Euler sums and finite and symmetric
(alternating) multiple \(T\)-values}, Axioms \textbf{13} (2024), 210.
\href{https://doi.org/10.3390/axioms13040210}{doi:10.3390/axioms13040210}.

\bibitem{Zlobin}
S.~A. Zlobin, \emph{Special values of generalized polylogarithms},
\arxiv{0712.1656v1}, 2007.

\end{thebibliography}
\end{document}